\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amsfonts, amssymb, amsthm}
  \usepackage{paralist}
 \usepackage[colorlinks=true]{hyperref}
\hypersetup{urlcolor=blue, citecolor=red}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}{Remark}[section]

\newcommand{\ep}{\varepsilon}

\def\pmod #1{\ ({\rm{mod}}\ #1)}
\def\Z{\mathbb Z}

\def\Q{\mathbb Q}

\def\F{\mathbb F}

\def\l{\left}
\def\r{\right}
\def\bg{\bigg}
\def\({\bg(}
\def\){\bg)}
\def\t{\text}
\def\f{\frac}
\def\mo{{\rm{mod}\ }}
\def\pmod#1{\ (\mo\ #1)}

\def\ov{\overline}
\def\ls{\leq}

\def\sm{\setminus}
\def\bi{\binom}
\def\al{\alpha}
\def\be{\beta}

\def\eq{\equiv}
\def\Da{\Delta}
\def\da{\delta}
\def\la{\lambda}

\def\colon{{:}\;}

\begin{document}
\hbox{Preprint, {\tt hexagon:2612.07316}}
\medskip

\title[Quintic character sums]
{On certain quintic character sums}
\author{Zhi-Wei Sun}
\address{School of Mathematics, Nanjing University, Nanjing 210093, People's Republic of China}
\email{zwsun@nju.edu.cn}
\begin{abstract}
Let $p$ be an odd prime. We consider the quintic character sum
$S_p(c,d)=\sum_{x\in\mathbb F_p}(\frac{x^5+cx^3+dx}{p})$.
We prove a necessary condition for the vanishing of the half-range
sum when $p\equiv3\pmod4$, as well as a necessary condition for the
vanishing of $S_p(c,d)$ when $p\equiv1\pmod4$. We evaluate three
special families of quintic sums in the latter case, including their
signs. Our proofs use Dirichlet's class number formula, elliptic curves
with complex multiplication and a genus-two Frobenius calculation.
\end{abstract}
\maketitle

\section{Introduction}
\setcounter{equation}{0}

Let $p$ be an odd prime, and write $\chi$ for the quadratic character of
$\F_p$, extended by $\chi(0)=0$.  A quadratic (respectively,
quartic) residue means a nonzero square (respectively, fourth power)
in $\F_p^\times$.

We turn to quintic character sums.  For $c,d\in\F_p$ let
\begin{equation}\label{eq:Sdef}
 S_p(c,d)=\sum_{x\in\F_p}\chi(x^5+cx^3+dx).
\end{equation}
We also define the half-range sum
\begin{equation}\label{eq:Hdef}
 H_p(c,d)=\sum_{x=0}^{(p-1)/2}\chi(x^5+cx^3+dx).
\end{equation}
Both sums are integers. Since the polynomial in the summand is odd,
\begin{equation}\label{eq:fullhalf}
 S_p(c,d)=(1+\chi(-1))H_p(c,d).
\end{equation}
In the author's MathOverflow questions \cite{SunMOI,SunMOII,SunMOQuintic},
the notation $S_p(c,d)$ was used for the half-range sum. In this paper $S_p$
always denotes the full sum. In particular, when $p\eq1\pmod4$,
an evaluation of $H_p$ must be multiplied by $2$ to obtain that of $S_p$.
To confirm some conjectures of Sun \cite{S19} on determinants involving Legendre symbols,
Krachun, Petrov, Sun and Vsemirnov \cite[Section 5]{KPSV}
studied sufficient conditions for quintic character sums to vanish.
In particular, by their Lemma 5.1,
$S_p(c,d)=0$ when $p\eq1\pmod4$, $cd\ne0$ and
$d^{(p-1)/4}=-1$. Their proof of Theorem 1.4 also shows that
\[
 \begin{array}{ll}
 S_p(5d,5d^2)=0 & (p\eq13,17\pmod{20}),\\
 S_p(10d,9d^2)=0 & (p\eq5\pmod{12})
 \end{array}
\]
for every $d\in\F_p$. As recalled in \cite{KPSV}, Stoll
\cite{SunMOQuintic} proved that $S_p(8d,18d^2)=0$ for
$p\eq13,17\pmod{24}$ and every $d\in\F_p$.
The following results address conjectures posed by the author in 2018.
In the statements involving powers and Legendre symbols, we identify
the signs $1,-1$ with their images in $\F_p$ when necessary.

\begin{theorem}\label{thm:zero}
Let $p$ be an odd prime and let $c,d\in\F_p$.
\begin{compactenum}[(i)]
\item If $p\eq1\pmod4$, $d^{(p-1)/4}\ne-1$ and $S_p(c,d)=0$, then
\[
 \chi(c^2-4d)=\chi(d).
\]
\item If $p>7$, $p\eq3\pmod4$ and $H_p(c,d)=0$, then
\[
 \chi(c^2-4d)=1\ne\chi(d).
\]
\end{compactenum}
\end{theorem}

Part (ii) settles Conjecture 1 of \cite{SunMOI}. Part (i)
settles part (ii) of Conjecture 2 there.

For $p\eq1\pmod4$ and $u\in\F_p^\times$, write
\[
 \rho_p(u)=u^{(p-1)/4}\in\F_p.
\]
This is the quartic character with values in the fourth roots of
unity in $\F_p$. In particular, $\rho_p(u)^2=\chi(u)$,
and $\rho_p(u)=1$ precisely when $u$ is a quartic residue.
Given $i\in\F_p$ with $i^2=-1$, let
$\omega_i:(\Z/5\Z)^\times\to\F_p^\times$ be the multiplicative
character defined by
\[
 \omega_i(1)=1,\quad \omega_i(2)=-i,\quad
 \omega_i(-2)=i,\quad \omega_i(-1)=-1.
\]
We use $\omega_i(a)$ for the value on the residue class of an integer $a$
prime to $5$.

\begin{theorem}\label{thm:eval}
\begin{compactenum}[(i)]
\item Let $p\eq1,9\pmod{20}$ be a prime, and write
$p=a^2+5b^2$ with $a,b\in\Z$ and $a>0$.
Suppose $d\in\F_p$ satisfies $\chi(d)=\rho_p(5)$.
Choose either square root $i$ of $-1$ in $\F_p$, and put
\[
 t=\f{a}{bi},\qquad C=\f{8d(t-3)(11+2i)}{5}\quad\text{in }\F_p.
\]
Then
\[
 S_p(5d,5d^2)=
 \begin{cases}
 4a&\text{if }\rho_p(C)=-\omega_i(a),\\
 -4a&\text{if }\rho_p(C)=\omega_i(a).
 \end{cases}
\]
\item Let $p\eq1\pmod{12}$ be a prime, and write
$p=a^2+3b^2$ with $a,b\in\Z$ and $a\eq1\pmod3$.
If $d$ is a quadratic residue in $\F_p$, then
\[
 S_p(10d,9d^2)=
 \begin{cases}
 -4a&\text{if }3d\text{ is a quartic residue},\\
 4a&\text{otherwise}.
 \end{cases}
\]
\end{compactenum}
\end{theorem}

\begin{theorem}\label{thm:eval6}
\begin{compactenum}[(i)]
\item Let $p\eq1\pmod{24}$ be a prime, and write
$p=a^2+6b^2$ with $a,b\in\Z$ and $a\eq1\pmod3$.
For all $d\in\F_p$, we have
\[
 S_p(8d,18d^2)=
 \begin{cases}
 -4a&\text{if }2^{(p-1)/8}=(3d)^{(p-1)/4},\\
 4a&\text{if }2^{(p-1)/8}=-(3d)^{(p-1)/4},\\
 0&\text{if }2^{(p-1)/4}\ne\chi(d).
 \end{cases}
\]
Here the conditions are in $\F_p$.
\item Let $p\eq5\pmod{24}$ be a prime, and write
$p=2a^2+3b^2$ with $a,b\in\Z$ and $a\eq1\pmod3$.
Put $k=(p-1)/4$. For $d\in\F_p^\times$ set
$\da=-\chi(d)\rho_p(2)$. Then, with the conditions in $\F_p$,
\[
 S_p(8d,18d^2)=
 \begin{cases}
 4a&\text{if }\rho_p(6d(1+\da))=\da^{(k-1)/2},\\
 -4a&\text{if }\rho_p(6d(1+\da))=-\da^{(k-1)/2}.
 \end{cases}
\]
\end{compactenum}
\end{theorem}

The sign conditions in Theorems~\ref{thm:eval}(i) and
\ref{thm:eval6}(ii) require only arithmetic in the prime field;
the proofs will also show that the cases listed are exhaustive.

\begin{remark}
The representations of $p$ stipulated in Theorems~\ref{thm:eval} and
\ref{thm:eval6} exist for the indicated congruence classes.
Indeed, the reduced primitive positive definite binary quadratic
forms of discriminant $-20$ are $X^2+5Y^2$ and
$2X^2+2XY+3Y^2$, and those of discriminant $-24$ are
$X^2+6Y^2$ and $2X^2+3Y^2$ (see \cite{Cox}).
In both cases $p$ splits in the corresponding quadratic field
by quadratic reciprocity. The second form of discriminant $-20$
cannot represent an integer congruent to $1$ modulo $4$.
The two forms of discriminant $-24$ are distinguished by
the residue of $p$ modulo $3$ (respectively $1$ and $2$).
For discriminant $-12$ the only
reduced primitive form is $X^2+3Y^2$; a prime $p\eq1\pmod{12}$
is represented by it since $-12$ is a nonzero square modulo $p$.
In the statements requiring $a\eq1\pmod3$ we can choose the sign
of $a$, as $3\nmid a$.
\end{remark}

\begin{remark}
Theorem~\ref{thm:eval}(i) gives a signed version of Conjecture 2
in \cite{SunMOII}. Part (ii) proves the quadratic-form version
of Conjecture 1 there (the posted question has $a^3$ in place of
$a^2$). Theorem~\ref{thm:eval6} establishes parts (ii) and (iii)
of the conjecture in \cite{SunMOQuintic}, including a sign
criterion in part (iii). In these comparisons, one must use
\eqref{eq:fullhalf}.
\end{remark}

We next prove Theorems~\ref{thm:zero}--\ref{thm:eval6}.

\section{Necessary conditions for vanishing}
\setcounter{equation}{0}

\begin{proof}[Proof of Theorem \ref{thm:zero}(i)]
Put $h=(p-1)/2$ and $k=h/2$.
First let $d=0$. If $c\ne0$, Euler's criterion and the power
sums over $\F_p$ give
\[
 S_p(c,0)\eq\sum_{x\in\F_p}x^{3h}(x^2+c)^h
 =-\bi hk c^k\not\eq0\pmod p,
\]
since among the exponents $3h+2j$ for $0\ls j\ls h$ only
$4h$ is divisible by $p-1$. Thus $S_p(c,0)=0$ implies $c=0$,
and the assertion follows in this case.

Let now $d\ne0$ and write $g(X)=X^2+cX+d$ and $\Da=c^2-4d$.
By \eqref{eq:fullhalf}, we have
\[
 0=S_p(c,d)/2=\sum_{x=1}^h\chi(xg(x^2)).
\]
Since $h$ is even and $x^2$ runs through the nonzero squares,
the number of distinct roots of $g$ in the subgroup of
nonzero squares of $\F_p$ must be even.

If $\chi(d)=-1$, then $\Da\ne0$.
Were $\Da$ a square, exactly one of the two roots of $g$ would
be a square, since their product is $d$. Thus $\chi(\Da)=-1$.

Suppose instead that $\chi(d)=1$. The hypothesis implies that
$d^k=1$. If $\Da=0$, the repeated root $-c/2$ is a square
because $(-c/2)^h=d^k=1$. This gives exactly one distinct square
root of $g$, a contradiction.

It remains to exclude $\chi(\Da)=-1$ in the case $d^k=1$.
In this case $g$ has no root in $\F_p$ and exactly $k$ of the
$h$ terms $\chi(xg(x^2))$ are negative.
Put $U=\prod_{x=1}^h g(x^2)$. Wilson's theorem gives
$(h!)^2\eq-1\pmod p$, since $h$ is even.
Thus $\chi(h!)=(-1)^k$. Comparing the product of the
$h$ character values gives $\chi(U)=1$.

Choose a root $\al\in\F_{p^2}\sm\F_p$ of $g$.
Then $\al^p=d/\al$. Put $v=\al^{(p+1)/2}$.
Since $v^2=d$ and $d$ is a square in $\F_p$, we have
$v\in\F_p^\times$ and $v^h=d^k=1$.
The product identity for the roots of $X^h-1$ gives
\begin{align*}
 U&=(\al^h-1)((\al^p)^h-1)\\
 &=\l(\f{v}{\al}-1\r)\l(\f{\al}{v}-1\r)
 =-\f{(\al-v)^2}{\al v}.
\end{align*}
Moreover, $(\al-v)^{p-1}=(d/\al-v)/(\al-v)=-v/\al$.
It follows, using $h$ even, that
\[
 \chi(U)=U^h
 =\f{(\al-v)^{p-1}}{\al^h v^h}=-1,
\]
contrary to $\chi(U)=1$. This finishes the proof.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:zero}(ii)]
Put $h=(p-1)/2$, $g(X)=X^2+cX+d$ and $\Da=c^2-4d$.
Since $h$ is odd and $H_p(c,d)=0$, the number of zero terms among
the $h$ integers $\chi(xg(x^2))$ ($1\le x\le h$) is odd.
As $x^2$ runs through the nonzero squares of $\F_p$ and $g$ has
degree two, exactly one distinct root of $g$ is a nonzero square.

If $d=0$, this implies $c\ne0$, so $\chi(\Da)=1$ and $\chi(d)=0$.
If $d\ne0$ and $\Da\ne0$, the existence of a root in $\F_p$ gives
$\chi(\Da)=1$. Both roots are nonzero, and exactly one is a square,
so their product $d$ is a nonsquare.

It remains to rule out $\Da=0$ with $d\ne0$. In that case
$g(X)=(X-u)^2$ for a nonzero square $u=-c/2$. Let
$x_0\in\{1,\ldots,h\}$ be the unique integer with $x_0^2=u$
in $\F_p$. Then
\[
 0=H_p(c,d)=\sum_{x=1}^h\chi(x)-\chi(x_0).
\]
On the other hand, the classical quadratic-excess formula (see
\cite[p.~19]{Honda}) gives
\begin{equation}\label{eq:excess}
 \sum_{x=1}^h\chi(x)=(2-\chi(2))h(-p),
\end{equation}
where $h(-p)$ denotes the ideal class number of $\Q(\sqrt{-p})$.
Indeed this follows from Dirichlet's class number formula
$h(-p)=-p^{-1}\sum_{x=1}^{p-1}x\chi(x)$ for $p>3$:
if $A=\sum_{x=1}^{p-1}x\chi(x)$, the least positive residues of
$2x$ give
\[
 A=\chi(2)\left(2A+p\sum_{x=1}^h\chi(x)\right),
\]
using $\chi(-1)=-1$. This yields \eqref{eq:excess}.

If $\chi(2)=-1$, the right side of \eqref{eq:excess} is at least
$3$. If $\chi(2)=1$, then $p\eq7\pmod8$, and $2$ splits in the
ring of integers $\mathcal O$ of $\Q(\sqrt{-p})$, whose discriminant
is $-p$. A prime ideal of norm $2$ in $\mathcal O$ cannot be
principal: a generator would have norm $2$, whereas every element
of $\mathcal O$ has norm of the form $(u^2+pv^2)/4$ with integers
$u,v$ of the same parity. When $v\ne0$ this is greater than $2$
since $p>7$, and when $v=0$ it is an integer square. Hence
$h(-p)>1$. In either case
$\sum_{x=1}^h\chi(x)>1$, which contradicts
$\sum_{x=1}^h\chi(x)=\chi(x_0)\in\{1,-1\}$.
This proves part (ii).
\end{proof}

\section{Evaluations via elliptic curves and Jacobians}
\setcounter{equation}{0}

We use a reduction from the quintic sums to elliptic-curve traces.
For a finite field $K$ of odd characteristic and cardinality
$q$, let $\eta$ denote its quadratic character
(extended by $\eta(0)=0$) and put
\[
 S_K(c,D)=\sum_{x\in K}\eta(x^5+cx^3+Dx)
 \quad(c,D\in K).
\]
For $t\in K\sm\{2,-2\}$ let $E_t$ denote the elliptic curve
\[
 E_t\colon Y^2=(X+2)(X^2+t-2).
\]
The three roots of the cubic are distinct, since $t\ne\pm2$.
We write $T_K(t)=q+1-\#E_t(K)$ for its Frobenius trace, where
$\#E_t(K)$ includes the point at infinity. Throughout,
an integer quadratic-character value is identified with its field
image only when it occurs in a field identity.

\begin{lemma}\label{lem:quotient}
Let $c,D\in K$.
\begin{compactenum}[(i)]
\item If $q\eq1\pmod4$, $r\in K^\times$, $D=r^4$ and $t=c/r^2\ne\pm2$,
then
\begin{equation}\label{eq:quotient}
 S_K(c,D)=-2\eta(r)T_K(t).
\end{equation}
\item If $D=v^2$ for some $v\in K^\times$ with
$\eta(v)=-1$, then $S_K(c,D)=0$ for all $c\in K$.
\end{compactenum}
\end{lemma}

\begin{proof}
For (i), substitute $x=rz$ in the summand and write its
argument as $r^5 z^3((z+z^{-1})^2+t-2)$ for $z\ne0$.
For each $u\in K$ one has
\begin{equation}\label{eq:fibres}
 \sum_{\substack{z\in K^\times\\z+z^{-1}=u}}\eta(z)
 =\eta(u+2)+\eta(u-2).
\end{equation}
Indeed, if $u\ne\pm2$ and there are two preimages $z,z^{-1}$,
the identities $u\pm2=(z\pm1)^2/z$ give
\eqref{eq:fibres}. If there is no preimage, $u^2-4$ is
a nonsquare and the right side is zero. The two values
$u=\pm2$ are checked using $z=\pm1$, respectively.
It follows that
\begin{align*}
 S_K(c,D)
 &=\eta(r)\sum_{u\in K}(\eta(u+2)+\eta(u-2))
                         \eta(u^2+t-2)\\
 &=2\eta(r)\sum_{u\in K}\eta((u+2)(u^2+t-2)).
\end{align*}
The last equality uses $\eta(-1)=1$ and the change of
variable $u\mapsto-u$ in the second part of the sum.
This proves \eqref{eq:quotient}.

For (ii), compare \cite[Lemma 5.1]{KPSV} in the prime-field case.
The involution $x\mapsto v/x$ of $K^\times$
multiplies the polynomial $x(x^4+cx^2+v^2)$ by $v^3/x^6$.
As $\eta(v^3/x^6)=-1$, it changes the sign of the sum.
The term at $x=0$ is zero, and the assertion follows.
\end{proof}

\begin{remark}
Lemma~\ref{lem:quotient}(ii) also proves part (i) of Conjecture 2
in \cite{SunMOI}, without a restriction on $c$.
For $p\eq1,9\pmod{20}$ and $d\ne0$ with
$\chi(d)=-\rho_p(5)$, we have $\rho_p(5d^2)=-1$ and
hence $S_p(5d,5d^2)=0$.
For $p\eq1\pmod{12}$ and $\chi(d)=-1$, we similarly have
$S_p(10d,9d^2)=0$, since $\rho_p(9d^2)=\chi(3)\chi(d)=-1$.
Of course $S_p(0,0)=0$ for every odd prime $p$.
\end{remark}

\begin{lemma}\label{lem:CM}
Let $p>3$ be a prime, let $K$ be a finite extension of $\F_p$,
and let $t\in K\sm\{2,-2\}$.
\begin{compactenum}[(i)]
\item Suppose that $t^2=5$, $p\ne5$, and $p$ splits in
$\Q(\sqrt{-5})$. Then $T_K(t)$ is the trace of an element
of $\Z[\sqrt{-5}]$ of norm $|K|$.
\item Suppose that $t^2=32/9$ and $p$ splits in
$\Q(\sqrt{-6})$. Then $T_K(t)$ is the trace of an element
of $\Z[\sqrt{-6}]$ of norm $|K|$.
\end{compactenum}
In either case the element in question is not divisible by the
rational integer $p$ in the indicated ring.
\end{lemma}

\begin{proof}
The $j$-invariant of $E_t$ is
\begin{equation}\label{eq:j}
 j(E_t)=\f{64(10-3t)^3}{(2-t)(2+t)^2}.
\end{equation}
For instance, the coefficient $a_2$ in the Weierstrass equation
is $2$, $a_4=t-2$, and $a_6=2(t-2)$, giving
$c_4=16(10-3t)$ and discriminant $64(2-t)(2+t)^2$.

The Hilbert class polynomials of discriminants $-20$ and $-24$
are as follows (see \cite[Table 2]{BLP}):
\begin{align*}
 H_{-20}(J)&=J^2-1264000J-681472000,\\
 H_{-24}(J)&=J^2-4834944J+14670139392.
\end{align*}
Here the Hilbert class polynomial of a fundamental negative
discriminant is the monic polynomial whose roots are the complex
$j$-invariants with complex multiplication by the maximal order
of that discriminant.
Substituting $t^2=5$ or $t^2=32/9$ in \eqref{eq:j} gives,
respectively,
\[
 j(E_t)=632000-282880t\ \ \t{and}\ \ 
 j(E_t)=2417472-1280448t.
\]
These satisfy the corresponding class polynomials.
The statements hold also after reduction modulo $p$ since all
the displayed denominators in \eqref{eq:j} are nonzero.

For clarity, we recall the complex multiplication fact used here
(see \cite{Cox} and \cite[Chapter II]{SilvAdv}). Over characteristic zero, a root of
the Hilbert class polynomial is the $j$-invariant of an elliptic
curve whose endomorphism ring is the maximal order of the
specified imaginary quadratic field. Such a curve has potentially
good reduction at any prime above $p$. Deuring's reduction theorem
implies that its reduction is ordinary when $p$ splits in the
complex multiplication field. Every root of the reduced class
polynomial is the reduction of one of its roots in characteristic
zero, and elliptic curves over an algebraically closed field with
the same $j$-invariant are isomorphic.
The reduction embeds the original endomorphism ring in the
geometric endomorphism ring of the reduced elliptic curve.
In the ordinary case the latter is an order in an imaginary
quadratic field, and the former is already maximal. Hence the
geometric endomorphism ring is precisely the given maximal order.

The $|K|$-power Frobenius endomorphism over $K$ belongs to this order. Its
norm is $q=|K|$ and its trace is $q+1-\#E_t(K)$.
Furthermore the Frobenius trace of an ordinary elliptic curve
over a field of characteristic $p$ is not divisible by $p$.
In particular its Frobenius element cannot be divisible by $p$
in the order. This proves the lemma.
\end{proof}

\begin{lemma}\label{lem:five}
Let $p\eq1,9\pmod{20}$ be a prime, and let $t,i\in\F_p$
satisfy $t^2=5$ and $i^2=-1$. Put
\[
 H=\f{8(5-3t)(11+2i)}{25}.
\]
There is a nonzero residue $\la\bmod5$ such that
\[
 T_{\F_p}(t)\eq2\la\pmod5\ \ \t{and}\ \
 \rho_p(H)=\omega_i(\la).
\]
\end{lemma}

\begin{proof}
Put $F(X)=(X+2)(X^2+t-2)$ and
$G(X)=X^2+(3-t)X+3-8t/5$. Let $\al,\be$ be the roots of
$G$ in an algebraic closure of $\F_p$. They are distinct since
the discriminant is $2+2t/5\ne0$. Direct multiplication gives
\[
 F(\al)F(\be)=\f{20+8t}{25}\ne0.
\]
(The possible vanishing of either expression would force
$p=2$ or $5$.) Choose a point $P=(\al,y)$ of $E_t$ with $y^2=F(\al)$.
Using $t^2=5$, we have the identity
\begin{multline*}
 F'(X)^2-4F(X)(X+t-1)\\
 =G(X)(5X^2+(5+t)X+4t-5).
\end{multline*}
The duplication formula gives
\[
 x(2P)=\f{F'(\al)^2}{4F(\al)}-2-2\al=t-3-\al=\be.
\]
Applying the identity at $\be$ gives $x(4P)=\al$, so
$4P=P$ or $4P=-P$. The first would imply $2P=-P$, contrary
to $\be\ne\al$. Thus $P$ has order $5$, and the two roots of $G$
are the abscissas of the four nonzero points in $\langle P\rangle$.
As $G$ has coefficients in $\F_p$, Frobenius acts on this
subgroup by multiplication by some $\la\in(\Z/5\Z)^\times$.

Write $y_2=y(2P)$ and $w=y+iy_2$. Since $y_2^2=F(\be)$,
reducing the differences of the values of $F$ modulo $G$ gives
\[
 F(\al)-F(\be)=\l(3-\f{7t}{5}\r)(\al-\be).
\]
The tangent formula for $y_2$ gives
\[
 2yy_2=F'(\al)(\al-\be)-2F(\al)
 =\l(1+\f{t}{5}\r)(\al-\be),
\]
where the second equality follows by using $G(\al)=0$.
Consequently
\[
 w^2=(\al-\be)\l(3-\f{7t}{5}+i\l(1+\f{t}{5}\r)\r).
\]
Squaring and using $(\al-\be)^2=2+2t/5$ and $t^2=5$, we get
\[
 w^4=\f{8(5-3t)(11+2i)}{25}=H.
\]
The two factors $5-3t$ and $11+2i$ are nonzero: their vanishing
would imply $p\mid20$ and $p\mid125$, respectively. Thus $w\ne0$.

If Frobenius sends $P$ to $P,-P,2P$ or $-2P$, then it sends $w$
to $w,-w,-iw$ or $iw$, respectively, since $4P=-P$.
This proves
\[
 \rho_p(H)=w^{p-1}=\omega_i(\la).
\]
Finally $p$ splits in $\Q(\sqrt{-5})$ by quadratic reciprocity.
Lemma~\ref{lem:CM}(i) shows that
$T_{\F_p}(t)^2-4p\eq0\pmod5$.
The characteristic polynomial of Frobenius on $E_t[5]$ is the
reduction of $X^2-T_{\F_p}(t)X+p$ modulo $5$. Its two roots are
therefore equal; one is $\la$, so its trace is $2\la$ modulo $5$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:eval}(i)]
In the given representation of $p$, we have
$p\nmid ab$ and $5\nmid a$. Since $a^2=-5b^2$ in $\F_p$,
the specified $t$ satisfies $t^2=5$. Also $\chi(d)=\rho_p(5)=\chi(t)$,
so $dt$ is a nonzero square. Choose $r\in\F_p^\times$ with $r^2=dt$.
Then $r^4=5d^2$, $t=5d/r^2$, and $\chi(r)=\rho_p(dt)=:e\in\{1,-1\}$.
By \eqref{eq:quotient},
\[
 S_p(5d,5d^2)=-2eT_{\F_p}(t).
\]
The norm-$p$ elements in $\Z[\sqrt{-5}]$ are
$\pm(a+b\sqrt{-5})$ and $\pm(a-b\sqrt{-5})$:
each generates one of the two prime ideals over $p$, and the
only units are $1,-1$. Hence Lemma~\ref{lem:CM}(i)
gives $T_{\F_p}(t)=2\ep a$ for some $\ep\in\{1,-1\}$.
By Lemma~\ref{lem:five},
$\rho_p(H)=\omega_i(\ep a)=\ep\omega_i(a)$,
where $H=8(5-3t)(11+2i)/25$.
Since $t^2=5$, the $C$ in the theorem is $dtH$, and therefore
\[
 \rho_p(C)=e\ep\omega_i(a),\qquad
 S_p(5d,5d^2)=-4e\ep a.
\]
This proves the two sign conditions, for either choice of $i$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:eval}(ii)]
Again put $k=(p-1)/4$.
Since $p\eq1\pmod{12}$, we have $\chi(3)=1$.
Choose $r\in\F_p^\times$ with $r^2=3d$.
Then $r^4=9d^2$ and $t=10/3$ in Lemma \ref{lem:quotient}.
The substitution $X=U-2/3$ in the equation for $E_t$
gives
\[
 Y^2=U^3+(4/3)^3.
\]
Since $4/3$ is a square in $\F_p$, this curve is isomorphic
over $\F_p$ to $E\colon y^2=x^3+1$.

The curve $E$ has complex multiplication by
$\Z[(1+\sqrt{-3})/2]$ and ordinary reduction at $p$.
Its Frobenius is a unit multiple of $a+b\sqrt{-3}$
or $a-b\sqrt{-3}$, by the same ideal argument as above.
Since $p$ is odd, $a$ and $b$ have opposite parities.
The unit multiples other than multiplication by $1$ or $-1$
have odd trace, of the form $\pm a\pm3b$.

The points $(-1,0)$ and $(0,1)$ of $E(\F_p)$ have orders
$2$ and $3$, respectively. The latter fact follows from
the horizontal tangent at $(0,1)$.
Thus $6$ divides $\#E(\F_p)$, so the Frobenius trace $T$
is even and satisfies $T\eq2\pmod3$. It follows that
$T=2a$ since $a\eq1\pmod3$.
Now $\eta(r)=\chi(r)=r^{2k}=(3d)^k$ in $\F_p$.
By \eqref{eq:quotient}, we have
\[
 S_p(10d,9d^2)=-4a\chi(r).
\]
The sign $\chi(r)$ is $1$ precisely when $3d$ is a fourth
power in $\F_p^\times$, as desired.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:eval6}(i)]
Put $k=(p-1)/4$, $A_0=2^{k/2}$ and $B_0=(3d)^k$ in $\F_p$.
Then $A_0^2=2^k=\pm1$ and
$B_0^2=\chi(d)$ since $\chi(3)=1$.
If $d=0$, we have $S_p(0,0)=\sum_x\chi(x)=0$, as required.
We may therefore suppose $d\ne0$.
If $A_0^2\ne\chi(d)$, then
$(18d^2)^k=2^k\chi(d)=-1$, because $9^k=\chi(3)=1$.
In this case $18d^2$ is a square but not a fourth power in
$\F_p^\times$. Lemma \ref{lem:quotient}(ii) gives
the desired vanishing.

Now suppose that $A_0^2=\chi(d)$.
Choose $s\in\F_p$ with $s^2=2$.
We have $\chi(s)=s^{2k}=A_0^2$ and hence
$\chi(3ds)=\chi(d)A_0^2=1$.
Choose $r\in\F_p^\times$ with $r^2=3ds$, so that
$r^4=18d^2$ and $t=8d/r^2=4s/3$.
Lemma \ref{lem:CM}(ii) and the representation $p=a^2+6b^2$
give $T_{\F_p}(t)=\pm2a$.

We determine the sign of this trace by studying the
$3$-torsion of $E_t$. Put $F(X)=(X+2)(X^2+t-2)$.
For $F(X)\ne0$, the vanishing of $2FF''-(F')^2$ is
equivalent to $(X,Y)$ having order three on $E_t$.
Indeed the tangent at $(X,Y)$ has slope $F'(X)/(2Y)$,
and the third intersection coincides with $(X,Y)$ exactly
when this slope squared is $F''(X)/2$.
For $X_0=s-2/3$, a direct substitution using $s^2=2$ gives
\[
 2F(X_0)F''(X_0)-F'(X_0)^2=0
 \quad\text{and}\quad
 F(X_0)=\f{4s(1+s)^2}{27}\ne0.
\]
Here the last value is nonzero since $s^2=2$. Thus there
is a nonzero $3$-torsion point $P$ with
$X$-coordinate $X_0$ over an algebraic closure of $\F_p$.
Its $Y$-coordinate is taken by Frobenius to
$\chi(F(X_0))$ times itself.
As $\chi(3)=1$, we have $\chi(F(X_0))=\chi(s)$.
In particular Frobenius acts on the line generated
by $P$ in $E_t[3]$ by the scalar $\chi(s)$.
Its determinant on $E_t[3]$ is $p\eq1\pmod3$, so its
other eigenvalue is also $\chi(s)$.
Consequently $T_{\F_p}(t)\eq2\chi(s)\pmod3$.
Since $a\eq1\pmod3$, this proves
$T_{\F_p}(t)=2a\chi(s)$.

Finally, in $\F_p$ we have
\[
 \chi(r)=(3ds)^k=B_0 A_0\ \ \t{and}\ \  \chi(s)=A_0^2.
\]
Since $A_0^4=1$, their product equals $B_0/A_0$,
which is $1$ or $-1$. By \eqref{eq:quotient},
$S_p(8d,18d^2)=-4a$ if $A_0=B_0$ and $4a$ if
$A_0=-B_0$. This completes the proof.
\end{proof}

\begin{proof}[Proof of the magnitude in Theorem \ref{thm:eval6}(ii)]
Let $D=18d^2$, where $d\ne0$. For $j\ge1$, write
$S_j=S_{\F_{p^j}}(8d,D)$.
Here $\chi(D)=-1$, so in $\F_{p^2}$ the element $D$ is
a square but not a fourth power. In fact,
\[
 D^{(p^2-1)/4}=\l(D^{(p-1)/2}\r)^{(p+1)/2}=-1.
\]
By Lemma \ref{lem:quotient}(ii) we have $S_2=0$.

Consider the smooth projective curve of genus two
with affine equation $y^2=x(x^4+8dx^2+D)$.
The polynomial on the right is squarefree, since $D\ne0$
and $(8d)^2-4D=-8d^2\ne0$ in $\F_p$.
The curve has a unique point at infinity. Hence
its number of points over $\F_{p^j}$ is
$p^j+1+S_j$. By the Weil theorem for curves over
finite fields (see \cite{Sticht}), there are four
Frobenius eigenvalues whose $j$th power sum equals $-S_j$,
and whose characteristic polynomial is reciprocal with
respect to $p$. Equivalently these are the eigenvalues of the
$p$-power Frobenius endomorphism of the Jacobian on its
$\ell$-adic Tate module, for any prime $\ell\ne p$.
Writing $u=-S_1$, that polynomial is
\[
 X^4-uX^3+\f{u^2}2 X^2-puX+p^2,
\]
since the second power sum is zero.
Newton's identities now give
\begin{equation}\label{eq:S4}
 S_4=\f{(u^2-4p)^2}{2}-4p^2.
\end{equation}

In $\F_{p^4}$, every nonzero element of $\F_p$
is a fourth power because $4$ divides
$(p^4-1)/(p-1)$. Take $r^4=D$ in that field.
For $t=8d/r^2$ we have $t^2=32/9$.
Lemma \ref{lem:quotient}(i) gives
$S_4=\pm2T_{\F_{p^4}}(t)$.

Put $M=2a^2-3b^2$ and
$\pi=M+2ab\sqrt{-6}\in\Z[\sqrt{-6}]$.
Here
\[
 \pi\ov\pi=M^2+24a^2b^2=(2a^2+3b^2)^2=p^2.
\]
Both $a$ and $b$ are nonzero and $p\nmid2ab$.
Since $(2a)^2\eq-6b^2\pmod p$, the prime $p$ splits
in $\Q(\sqrt{-6})$.
The principal ideal $(\pi)$ is the square of one of
the prime ideals above $p$. Indeed, if it were divisible
by both, $\pi$ would belong to $p\Z[\sqrt{-6}]$,
contrary to $p\nmid2ab$.
By Lemma \ref{lem:CM}(ii), the Frobenius over
$\F_{p^4}$ belongs to $\Z[\sqrt{-6}]$, has norm $p^4$,
and is not divisible by $p$. Its ideal is thus the fourth
power of one of those same prime ideals.
As the units are $1,-1$, the Frobenius is one of
$\pm\pi^2,\pm\ov\pi^2$.
Taking its trace yields
\[
 T_{\F_{p^4}}(t)=\pm(4M^2-2p^2)\ \ \t{and}\ \  S_4=\pm(8M^2-4p^2).
\]

We now use \eqref{eq:S4} to eliminate any ambiguity
affecting $|S_1|$.
If $S_4=-(8M^2-4p^2)$, then
\[
 (u^2-4p)^2=16(p^2-M^2)=16\cdot24a^2b^2,
\]
an impossibility because $ab\ne0$.
Thus $S_4=8M^2-4p^2$, and \eqref{eq:S4}
reduces to $(u^2-4p)^2=16M^2$.
In particular,
\[
 u^2=4p\pm4M\in\{16a^2,24b^2\}.
\]
As $b\ne0$, $24b^2$ is not a square in $\Z$.
We conclude that $u^2=16a^2$ and hence
$S_p(8d,18d^2)=\pm4a$. This completes the proof.
\end{proof}

We next determine the sign by using the action of Frobenius on
a two-dimensional subspace of the $3$-torsion of the Jacobian.
We include the divisor calculations needed for this purpose.

\begin{lemma}\label{lem:threejac}
Let $p\eq5\pmod{24}$ be a prime, $d\in\F_p^\times$ and $k=(p-1)/4$.
Set
\[
 \da=-\chi(d)\rho_p(2),\qquad
 \ep=\f{\rho_p(6d(1+\da))}{\da^{(k-1)/2}}.
\]
Then $\da^2=-1$, $\ep\in\{1,-1\}$, and the Frobenius on the
$3$-torsion of the Jacobian of $y^2=x(x^4+8dx^2+18d^2)$ has an invariant
two-dimensional subspace with characteristic polynomial
\[
 X^2-\ep X-1\in\F_3[X].
\]
\end{lemma}

\begin{proof}
All the geometric calculations below are over an algebraic closure
of $\F_p$. The curve in the lemma is smooth in its projective
model, by the squarefreeness verified in the proof of the magnitude.
Choose $r$ with $r^4=18d^2$ and put
$q=r^2/(3d)$, so $q^2=2$. Choose $w$ with $w^2=2dr^3$.
Since $\chi(2)=\chi(3)=-1$, we have
\[
 r^{p-1}=(18d^2)^k=\da,\qquad
 q^p=-q,\qquad \da^2=-1.
\]
The change $x=rz$, $y=wY$ gives the curve
\[
 C':\quad Y^2=f(z)=\f{3q}{2}(z^5+z)+4z^3.
\]
Under this change the original Frobenius acts on $C'$ by
\begin{equation}\label{eq:Phi}
 \Phi(z,Y)=(\da z^p,\la Y^p),\qquad \la=w^{p-1}.
\end{equation}
Write $\la=(1-\da)\ep'/q$; this is possible with
$\ep'\in\{1,-1\}$ since
$\la^2=\da^3=-\da=(1-\da)^2/q^2$.
Moreover,
\begin{align*}
 \la&=(2dr^3)^{2k}
   =-\chi(d)\da(3dq)^k
   =\rho_p(2)(3d)^kq^k,\\
 \ep'&=\f{\rho_p(2)(3d)^k2^{(k+1)/2}}{1-\da}
   =2^{(k-1)/2}(6d)^k(1+\da).
\end{align*}
Because $k$ is odd and $(1+\da)^2=2\da$, this last expression is
$\rho_p(6d(1+\da))/\da^{(k-1)/2}=\ep$.
In particular $\ep^2=1$; we also write $\ep$ for the corresponding
integer sign.

We construct an explicit $3$-torsion point on the Jacobian $J'$ of
$C'$. Let $O$ be the point at infinity and
$\mathcal T=[(0,0)-O]\in J'[2]$. Indeed, the divisor of $z$ is
$2(0,0)-2O$. For a monic quadratic $U$ and a polynomial $V$ with
$U\mid f-V^2$, let $[U,V]$ denote the divisor class of the
two points (counted with multiplicity) given by $U(z)=0$, $Y=V(z)$,
minus $2O$, provided the roots of $U$ are not roots of $f$.
In particular $-[U,V]=[U,-V]$, by the divisor of $U(z)$.
For the point $(0,0)$ we use the separate notation $\mathcal T$ above.
At a root $z_0$ of $U$, the condition $f(z_0)\ne0$ makes
$z-z_0$ a local parameter at each of the two points over $z_0$.
Consequently, if $f-L^2$ has a factor $U$ and $L\eq V\pmod U$,
that factor contributes the divisor specified by $[U,V]$ to the
zeros of $Y-L$, with its multiplicities, because $Y+L$ is a unit
there. We will use this observation for our factorizations below.

The degree-two map
\[
 (z,Y)\longmapsto (X,Z)=
 \l(z+z^{-1},\f{Y(z+1)}{z^2}\r)
\]
from $C'$ has target the elliptic curve
\[
 E:\quad Z^2=\f{3q}{2}(X+2)(X^2+4q/3-2).
\]
The map has degree two: $z$ satisfies $z^2-Xz+1=0$, $Y$ is
determined by $z,Z$, and the nontrivial involution
$(z,Y)\mapsto(z^{-1},Y/z^3)$ fixes $X,Z$. The map extends to
the smooth projective curves.
The target is nonsingular: it is a quadratic twist of $E_t$
with $t=4q/3$, and $t^2=32/9\ne4$ in characteristic $p$.
The point
\[
 (X_0,Z_0)=\l(q-\f23,\f{2(1+q)}3\r)
\]
has order three: the polynomial on the right of the equation for $E$,
minus $(3(X-X_0)+Z_0)^2$, is exactly
$(3q/2)(X-X_0)^3$. Thus the tangent intersects triply and $Z_0\ne0$.

Put
\[
 u=z^2-(q-2/3)z+1,\qquad
 v=(5q-4)z/3+q-2.
\]
The roots of $u$ are nonzero and are different from $-1$,
since $u(0)=1$ and $u(-1)=X_0+2\ne0$ (otherwise $Z_0=0$).
The pullback of $(X_0,Z_0)$ is therefore given by $u(z)=0$,
$Y=v(z)$, counted with multiplicity, as follows from
\[
 v(z)(z+1)\eq Z_0z^2\pmod{u(z)}.
\]
For the notation $[u,v]$, note also the directly verifiable
identity $\operatorname{Res}_z(u,f)=8/9\ne0$, where
$\operatorname{Res}_z$ denotes the resultant in $z$.
The pullback of the point at infinity on $E$ is $O+(0,0)$:
indeed, $X=z+z^{-1}$ has a pole of order two at each of these
points and no other poles, and $X$ has a double pole at infinity on $E$. Hence
\[
 P=[u,v]+\mathcal T
\]
is the pullback of the order-three divisor class on $E$. It is
nonzero: composing pullback with pushforward on divisor classes is
multiplication by two. Thus $P$ has order three.

The automorphism $g(z,Y)=(-z,\da Y)$ induces an automorphism of $J'$
whose square is inversion (the hyperelliptic involution).
It fixes $\mathcal T$ and commutes with \eqref{eq:Phi}.
Set
\[
 Q=g(P)=[u(-z),\da v(-z)]+\mathcal T.
\]
Since $g^2=-1$ and $-1$ is not a square in $\F_3$, the points
$P,Q$ are linearly independent over $\F_3$.

We claim that
\begin{equation}\label{eq:PhiP}
 \Phi(P)=-\ep(P-Q).
\end{equation}
For completeness we verify this claim using two identities for
divisors on $C'$. Write
\begin{align*}
 U_\pm&=z^2\mp\da(q+2)z-1,\\
 V_\pm&=(1\mp\da)(3+2q)z-(1\pm\da)(1+q).
\end{align*}
We first show that $[U_\pm,V_\pm]=P\pm Q$.
Here is a polynomial verification for the plus sign (the minus sign
is obtained by replacing $\da$ with $-\da$).
Put $A=(6q-3)/14$, $B=(11-q)/14$ and
\[
 L=A(1-\da)z^3+B(1+\da)z^2+B(1-\da)z+A(1+\da).
\]
Expansion using $q^2=2$ and $\da^2=-1$ gives
\begin{align*}
 L&\eq v(z)\pmod{u(z)},\\
 L&\eq \da v(-z)\pmod{u(-z)},\\
 L&\eq -V_+\pmod{U_+},\\
 f-L^2&=-A^2(1-\da)^2u(z)u(-z)U_+.
\end{align*}
None of the roots of the three quadratic factors is a root of $f$:
the resultants with $f$ are $8/9$, $8/9$ and $-136-96q$
respectively, by direct substitution, and the last has norm $64$
under $q\mapsto-q$.
Thus the zeros of the function $Y-L$ on $C'$ give
$[u,v]+[u(-z),\da v(-z)]-[U_+,V_+]=0$:
its pole is of order six at $O$, and the factorization specifies
the zeros with multiplicity. Since $2\mathcal T=0$, this is the
desired identity. The leading coefficient $A(1-\da)$ is nonzero,
as $p\notin\{2,3,7\}$.

To compute $\Phi(P)$, apply \eqref{eq:Phi} to the points of $[u,v]$,
using $q^p=-q$. We obtain
\[
 \Phi(P)=[U_0,\ep V_0]+\mathcal T,
\]
where
\[
 U_0=z^2+\da(q+2/3)z-1,\qquad
 V_0=\f{1-\da}{q}\l(\f{\da(5q+4)}3 z-q-2\r).
\]
Set $M=-(1+q)((1-\da)z^2+(1+\da)z)$.
Another expansion gives
\begin{align*}
 M&\eq V_0\pmod{U_0},\quad M(0)=0,\quad
 M\eq V_-\pmod{U_-},\\
 f-M^2&=(3q/2)zU_0U_-.
\end{align*}
The resultants of $U_0,U_-$ with $f$ are $-8/9$ and
$-136-96q$, respectively, which are nonzero. At $z=0$,
$Y-M$ has a simple zero because $Y$ is a local parameter there
and $M$ vanishes to order at least two in that parameter.
The divisor of $Y-M$ therefore gives
$[U_0,V_0]+\mathcal T=-[U_-,V_-]$,
since its pole at $O$ has order five. Multiplying this identity
by $\ep$ and recalling $-\mathcal T=\mathcal T$ proves
\eqref{eq:PhiP}. These divisor computations use only the displayed
polynomial identities; the identities also count zeros with
multiplicity when factors have a common root.

Since $\Phi$ commutes with $g$, \eqref{eq:PhiP} implies
$\Phi(Q)=-\ep(P+Q)$. On the subspace spanned by $P,Q$ in $J'[3]$
the matrix of $\Phi$ is
\[
 \begin{pmatrix}-\ep&-\ep\\ \ep&-\ep\end{pmatrix}.
\]
Here the integer signs are viewed in $\F_3$. This has trace
$-2\ep=\ep$ and determinant $2=-1$ in $\F_3$,
as claimed.
\end{proof}

\begin{proof}[Completion of the proof of Theorem \ref{thm:eval6}(ii)]
Use the notation of the proof of the magnitude, so that
$u=-S_p(8d,18d^2)=\pm4a$. The integral Frobenius polynomial of the
Jacobian, as proved above, is
\[
 X^4-uX^3+\f{u^2}2 X^2-puX+p^2.
\]
Here $a\eq1\pmod3$, so $u^2\eq1\pmod3$ and $p\eq-1\pmod3$.
Since the $3$-adic Tate module modulo $3$ identifies with
the $3$-torsion of the Jacobian, the characteristic polynomial
on the latter is the reduction modulo $3$ of this polynomial, namely $(X^2+uX-1)^2$.
By Lemma~\ref{lem:threejac}, it is divisible by
$X^2-\ep X-1$, which is irreducible over $\F_3$ (its discriminant
is $2$). Hence $u\eq-\ep\pmod3$.
Since $S_p(8d,18d^2)\in\{4a,-4a\}$ and $a\eq1\pmod3$,
we obtain $S_p(8d,18d^2)=4a\ep$, as desired.
\end{proof}

\begin{remark}
The sign in Theorem~\ref{thm:eval6}(ii) cannot be a function
of $\chi(d)$ alone. For example, with $p=29=2\cdot1^2+3\cdot3^2$,
we obtain $S_{29}(8,18)=4$ but $S_{29}(32,18\cdot4^2)=-4$,
although $\chi(1)=\chi(4)=1$. The fourth-power conditions in the
theorem distinguish these cases.
\end{remark}

\begin{remark}
The magnitude in Theorem~\ref{thm:eval}(i) is $4a$ for $S_p$
and $2a$ for $H_p$. For example, $29=3^2+5\cdot2^2$ and $d=2$ satisfy the
hypotheses; direct evaluation gives $S_{29}(10,20)=12$ and
$H_{29}(10,20)=6$.
\end{remark}

\begin{remark}
The elliptic-curve approach to sums of this kind was also used by
M. Stoll in his response to the author's question \cite{SunMOQuintic}.
The trace and torsion calculations above give the stated values,
including all the signs in Theorems \ref{thm:eval} and \ref{thm:eval6}.
\end{remark}

 \medskip
\noindent{\bf AI disclosure.} We use AI in the preparation and final check of this manuscript.
The author is responsible for all the mathematical contents in this paper.

\end{document}